\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=1in,bottom=1in,headheight=15pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,fancyhdr}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\IfFileExists{xcolor.sty}{\usepackage{xcolor}}{\usepackage{color}}
\usepackage{hyperref}
\definecolor{ink}{rgb}{0.0824,0.2196,0.3373}
\definecolor{accent}{rgb}{0,0.4157,0.4039}
\hypersetup{
  colorlinks=true,
  urlcolor=accent,
  linkcolor=accent,
  citecolor=accent,
  pdftitle={An energy-independent logarithmic bound on entanglement creation for singular 1/|r| interactions},
  pdfauthor={Thomas Shanahan}
}
\makeatletter
\IfFileExists{titlesec.sty}{%
  \usepackage{titlesec}%
  \titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{0.65em}{}%
  \titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{0.65em}{}%
}{%
  \renewcommand\section{\@startsection{section}{1}{\z@}{-3.2ex \@plus -1ex \@minus -.2ex}{1.6ex \@plus .2ex}{\normalfont\large\bfseries\color{ink}}}%
  \renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.4ex \@plus -0.8ex \@minus -.2ex}{1.1ex \@plus .2ex}{\normalfont\normalsize\bfseries\color{ink}}}%
}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\one}{\mathbf 1}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\sch}[1]{\mathfrak S_{#1}}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\poly}{\operatorname{poly}}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\bfseries MATHEMATICAL PHYSICS \hfill Research manuscript \quad 4 January 2027\par}
\vspace{12pt}
{\raggedright\noindent\color{ink}\fontsize{20}{24}\selectfont\bfseries An energy-independent logarithmic bound\\ on entanglement creation\\ for singular $1/|r|$ interactions\par}
\vspace{7pt}
{\raggedright\noindent\large Phase-space clustering, a universal random-phase entropy lower bound, and semiclassical non-uniqueness under Newtonian gravity\par}
\vspace{9pt}
\noindent{\normalsize Thomas Shanahan\par}
\vspace{2pt}
\noindent{\small Independent Researcher \quad $\cdot$ \quad ORCID \href{https://orcid.org/0009-0002-8914-5603}{0009-0002-8914-5603}\par}
\vspace{10pt}
{\color{accent}\hrule height 0.8pt}
\vspace{10pt}
\noindent\textbf{Abstract.}
Fix a finite number of labeled particles in two or three dimensions interacting through singular $1/|r|$ Newtonian or Coulomb pair potentials. For every unit vector $\psi$ of finite initial entropy across a particle cut, including vectors on extensions by local ancillary Hilbert spaces, we bound the change of entanglement entropy under the Schr\"odinger evolution: $|S_A(U_h(t)\psi)-S_A(\psi)|\le C\log(2+|t|/h^3)$, where $C$ depends only on the particle system and not on $\psi$, $h$, or $t$. There is no position, momentum, or energy hypothesis. For Newtonian gravity, product inputs without ancillas attain this logarithmic order. Our second standalone tool is a random-phase lower bound for finite orthonormal families of bipartite unit vectors $\xi_j$ of finite entropy with positive probability weights $w_j$: averaging over independent uniform cube roots of unity $\zeta_j$ yields $\E S_A(\sum_j\sqrt{w_j}\zeta_j\xi_j)\ge \sum_j w_j S_A(\xi_j)-\log 2$. The loss $\log2$ does not depend on the dimension, the weights, or the number of summands. Independent $\pm1$ signs can violate this bound. Combining these two engines with semiclassical wave-packet spreading, we apply our bounds to the six-body Gaussian launch experiment for Newtonian gravity: without any energy or second-moment constraint and using no theorem about classical explosion, we show that at \emph{every} fixed $t\ne0$ the same Gaussian law admits product preparations whose entropies differ by at least $(Ds(t)-o(1))\log(1/h)$. Here $s(t)>0$ is the fraction of classical launches that survive to time $t$, and $D$ is the number of spatial coordinates on the smaller side of the cut. A single norm-continuous product family has no limiting coefficient at any fixed $t\ne0$, simultaneously for every cut. In three dimensions at $t_h=h^{1/24}$, the attainable limiting coefficients across a three-versus-three cut over all pure product families without ancillas with the given Gaussian limit form exactly the interval $[0,9]$.

\section{Results}
Use mass coordinates $x_i=\sqrt{m_i}\,q_i$ and $p_i=\sqrt{m_i}\,v_i$, where $q_i,v_i$ are physical position and velocity and $h=\hbar$ in fixed units. Fix $N\ge2$, $d\in\{2,3\}$, positive masses $m_1,\dots,m_N>0$, and $G>0$. On $\bigotimes_{i=1}^N L^2(\R^d)$ put
\begin{equation}\label{ham}
 H_h=-\frac{h^2}2\Delta+V,\qquad
 V=-\sum_{i<j}\frac{Gm_i m_j}{|q_i-q_j|},\qquad U_h(t)=\exp(-\ii tH_h/h),
\end{equation}
where $H_h$ is defined rigorously as the unique self-adjoint operator associated with the closed semibounded quadratic form on $H^1(\R^{dN})$ constructed in Section~\ref{smooth} (agreeing with the operator sum on $H^2(\R^{3N})$ in $d=3$). All logs are natural. For a nontrivial bipartition $A|B$ let $S_A(\psi)$ denote the von Neumann entropy of the squared Schmidt coefficients of a unit vector. Write $a=\min(|A|,|B|)$ and $D=da$. Theorem~\ref{capacity} and Lemmas~\ref{cut}--\ref{control} allow arbitrary local ancillary Hilbert spaces on either side, with identity evolution. Theorem~\ref{sep}, Corollary~\ref{summary}, and the Gaussian application concern normalized products of one-particle wave functions \emph{without} ancillas.

\begin{theorem}[Uniform entropy bound]\label{capacity}
There is a finite $C$ depending only on the physical system such that for every cut and every unit vector of finite initial entropy,
\begin{equation}\label{cap}
 |S_A(U_h(t)\psi)-S_A(\psi)|\le C\log(2+|t|/h^3).
\end{equation}
There is no position, momentum, or energy assumption. As $T=|t|/h^3\to\infty$, the supremum of $S_A(U_h(t)\psi)$ over fully factorized inputs without ancillas lies between $c\log T$ and $C\log(2+T)$ for some $c>0$.
\end{theorem}

For bounded interactions in finite dimension, Eisert and Osborne \cite{EO06} bounded block entropies in chains with local interactions. Bravyi \cite{Bravyi07} proved a bound on the entangling rate without ancillas, and restricted results with ancillas. Van Acoleyen et al.\ \cite{VAMV13} and Mari\"en et al.\ \cite{MAVV16} proved the rate bound $C\|V\|\log\min(\dim\mathcal A,\dim\mathcal B)$ with ancillas, where $\mathcal A,\mathcal B$ are the interacting factors and $\hbar=1$. Continuum and infinite-dimensional entropy continuity bounds ordinarily require an explicit energy or second-moment constraint \cite{Winter16} (see also \cite{FLS22} for unbounded lattice boson transport under particle-number controls). Here the pair potential is singular and unbounded, the local Hilbert spaces are infinite-dimensional, and arbitrary local ancillas are permitted; nevertheless, the Coulomb/Newtonian scaling turns short-distance Kato smoothing and phase-space cube clustering into an unconditional logarithmic ceiling depending only on $|t|/h^3$.

\begin{remark}[Repulsive and mixed-sign $1/|r|$ Coulomb generality]
Sections~\ref{smooth}--\ref{schatten}, the upper bound~\eqref{cap} of Theorem~\ref{capacity}, and Lemma~\ref{control} below depend only on the pointwise modulus $|V_{ij}|=c_{ij}/|q_i-q_j|$ (each pair term enters with a sign $\pm 1$ that leaves the form-bound-zero estimate, Kato smoothing, and kernel estimates unchanged). Consequently~\eqref{cap} and Lemma~\ref{control} hold verbatim for repulsive or mixed-sign $1/|r|$ Coulomb interactions as well as attractive Newtonian gravity. The sign condition $V\le 0$ enters only in the form-sense energy estimate of Section~\ref{assembly} (while Sections~\ref{flow}--\ref{range} treat the attractive Newtonian flow).
\end{remark}

A second standalone ingredient of our proof is Lemma~\ref{mix} in Section~\ref{phase}: for any finitely many orthonormal bipartite unit vectors $\xi_j$ of finite entropy, any weights $w_j>0$ with $\sum_j w_j=1$, and independent uniform cube roots of unity $\zeta_j$,
\[
 \sum_j w_j S_A(\xi_j)-\log 2
 \ \le\ \E S_A\!\left(\sum_j\sqrt{w_j}\zeta_j\xi_j\right)
 \ \le\ \sum_j w_j S_A(\xi_j)+H(w).
\]
Whereas classical entanglement-of-superpositions results give upper bounds \cite{LPS06} or pointwise lower bounds that can fail to be positive in general \cite{Gour07,GR08}, interpolating a fourth-moment identity and differentiating at $q=1$ yields a dimension- and cardinality-independent $-\log 2$ average lower bound. The fourth-moment calculation itself is known. For independent phases on the circle it is in Haagerup and Musat \cite[(2.10)--(2.11) and Remark~2.8]{HM07} and, for states, in Nakata, Turner, and Murao \cite[(3)--(4)]{NTM12}. Cube roots of unity have the same moments up to the order needed. For noncommutative Khintchine inequalities in general see \cite{LP86,Buchholz01}. Nanda and Wang \cite{NW26} also use Schatten-norm interpolation for orthonormal superpositions. Their Proposition~1 gives, in finite dimensions, for every choice of phases and every $\alpha\in(1,\infty]$,
\[
 S_A\Big(\sum_j\sqrt{w_j}\zeta_j\xi_j\Big)\ \ge\ \sum_j w_j S_A^{(\alpha)}(\xi_j)-\frac{\alpha}{\alpha-1}H(w),
\]
where $S_A^{(\alpha)}$ is the R\'enyi-$\alpha$ entropy and the coefficient is $1$ for $\alpha=\infty$. That bound is pointwise and its loss grows with $H(w)$. Their Proposition~3 shows that no universal pointwise bound holds with the von Neumann entropies on the right and a fixed multiple of $H(w)$ as the loss. Lemma~\ref{mix} is an average over phases, keeps the von Neumann entropy on both sides, and loses at most $\log 2$ for any number of summands. We need an averaged bound of this kind, because the number of packets grows as $h\to0$. In Lemma~\ref{mix} itself independent $\pm1$ signs cannot replace the cube roots: they can violate both the factor-two fourth-moment bound and the $-\log 2$ entropy bound (Section~\ref{phase}).

We now turn to the semiclassical application. Fix the classical launch law $\mu$ of independent standard normal $q_i,v_i$. Let $\Phi_t$ be the classical flow of $|p|^2/2+V$ on its maximal collision-free existence interval (ending at either a collision or any non-collision singularity), and define
\[
 s(t)=\mu\{z:\Phi_u(z)\text{ exists without collision from }0\text{ through }t\}.
\]
This quantity is strictly positive and continuous on $\R$, with $s(0)=1$ (Section~\ref{flow}). We do not need to decide whether $s(t)$ is less than one. The prescription $N=6$, $m_i=1/6$, $G=1$, $d=3$ is the spatial Gaussian launch experiment of \cite[\S\S~1, 12, Theorem~12.3]{paper}, which establishes qualitative divergence $S_A\to\infty$ under weak convergence to $\mu$ without giving a rate. We use none of the theorems of \cite{paper}.

In concurrent work, Riku Tono \cite{RT27} proposes several related results in three dimensions. We describe version~1.7.0, whose drafts state that they await expert review; we have not checked their proofs. The constructions are pure product inputs with uniformly bounded initial second moments. One draft also estimates general pure inputs of two or six unit masses, again with uniformly bounded initial second moments and for an absolutely continuous limit law, under a condition on the coarse-grained information of the initial Husimi law. The error in that estimate is bounded by a multiple of the classically singular fraction of the limit law, which is $1-s(t)$ for the Gaussian law $\mu$. For two bodies this fraction is zero, and the drafts give different coefficients for the same Gaussian limit at every fixed $t>0$, including one choice of phases that serves for all such times. For six bodies and $0<t\le10^{-3}$, where the singular fraction is shown to be small, they separate the normalized limsup of one preparation from the normalized liminf of another across every cut. For these six-body preparations they do not claim that the individual limits exist. An earlier note alternates two such preparations in $h$, at a prescribed short time, to obtain one family without a limiting coefficient.

The drafts also give exact ranges at a prescribed fixed time: $[0,3]$ for two bodies, and for $N$ bodies the full region of coefficients that depend only on the size of the cut, hence the range $[0,3a]$ on a cut with smaller side $a$. These range results assume that almost every classical orbit is regular up to the chosen time and, for $N$ bodies, that the relevant blocks of the flow derivative are invertible. Part~VI, Section~3 derives this invertibility at almost every regular launch, for arbitrary positive masses and any $N$ in three dimensions, from tidal matrices, analyticity, and Newtonian scaling. Our Lemma~\ref{minor} uses the same ideas. Under the same two assumptions, the symmetric supplement to Part~VI reaches the largest possible coefficient on all cuts simultaneously at the chosen time. For suitable input profiles its formula gives $\min\{\sum_i\beta_i,3a\}$, which is the function $f_A$ below.

The results below differ in four respects. (i)~Theorem~\ref{capacity} and the ceiling in Corollary~\ref{summary} have no energy or second-moment hypothesis. (ii)~The separation in Theorem~\ref{sep} is positive at every fixed $t\ne0$ whatever the value of $s(t)>0$, for all $N\ge2$ and $d\in\{2,3\}$, without assuming that classical orbits survive almost surely. (iii)~A single \emph{norm-continuous} product family has oscillation at least $Ds(t)$ for every cut and every fixed $t\ne0$ simultaneously. (iv)~In the shrinking-time regime $h^{a/(4N)}\le |t_h|\to 0$ (e.g.\ $|t_h|=h^{1/24}$ for $N=6$), the attainable limiting coefficients over all pure product families with classical limit $\mu$ form the exact interval $[0,D]$, with no moment or regularity hypothesis. Our proofs use no theorem of \cite{paper} or \cite{RT27}.

Write $L=\log(1/h)$ for $0<h<\ee^{-1}$. A family has classical limit $\mu$ if its initial Husimi probability measures, in the convention of Section~\ref{grid}, converge weakly to the indicated law in mass coordinates. A \emph{profile} $\beta\in[0,d]^N$ specifies the logarithm of the number of packets per particle, divided by $L$, up to $o(1)$. Set
\[
 f_A(\beta)=\min\left\{\sum_i\beta_i,D\right\}.
\]
\begin{theorem}[Same Gaussian limit, different leading entropies]\label{sep}
There are deterministic normalized pure product inputs $\psi_h^\beta$, all with classical limit $\mu$ uniformly in $\beta$. Put $E_A(\beta,t)=S_A(U_h(t)\psi_h^\beta)/L$ (the dependence on $h$ is suppressed). For $\beta\ge\beta'$ coordinatewise, let $\Delta f=f_A(\beta)-f_A(\beta')$ and $b=\sum_i(\beta_i-\beta'_i)$. Then
\begin{align}
 s(t)f_A(\beta)-o(1)&\le E_A(\beta,t)
   \le s(t)f_A(\beta)+C_0(1-s(t))+o(1), \label{level}\\
 s(t)\Delta f-o(1)&\le E_A(\beta,t)-E_A(\beta',t)
   \le s(t)\Delta f+(1-s(t))b+o(1).\label{gap}
\end{align}
Here $C_0$ is a system constant. Errors are uniform over the profiles, cuts, and $t$ in each compact subset of $\R\setminus\{0\}$.

For equal exponents $\beta_i=u\in[0,d]$ one also has the exact law
\begin{equation}\label{early}
 E_A(\beta,t_h)=\min(Nu,D)+o(1)
 \quad\text{if}\quad h^{a/(4N)}\le |t_h|\longrightarrow0,
\end{equation}
uniformly in $u$. The same inputs work throughout.
\end{theorem}

\noindent\textbf{Consequences.}
For six particles in space, taking $\beta_i=3/2$ versus $\beta'_i=0$ gives a gap at least $3a\,s(t)L-o(L)$ on all cuts. The denser preparation grows on the logarithmic scale at every fixed $t\ne0$. At $|t_h|=h^{1/24}$, all three smaller-side sizes give exactly $\min(6u,3a)L+o(L)$. In particular the balanced cut realizes every coefficient in $[0,9]$.

At a fixed cut and fixed $t\ne0$, applying \eqref{gap} along equal-exponent profiles $\beta_i=u_k$ with step size $1/L$ gives consecutive jumps of size at most $N/L+o(1)=o(1)$, so without requiring monotonicity in $u$ the values fill $[E_A(0,t),E_A(D/N,t)]$ (an interval of length at least $Ds(t)-o(1)$) up to vanishing mesh. The endpoints can move with $h$. For each $0<\lambda<D$ and every sufficiently small \emph{fixed} $|t|>0$, one can obtain $S_A/L\to\lambda$ by choosing an $h$-dependent profile $\beta^{(h)}$ at each $h$, since $C_0(1-s(t))<\lambda<Ds(t)$ and the weak convergence to $\mu$ in Theorem~\ref{sep} is uniform in $\beta$ (so $\psi_h^{\beta^{(h)}}$ retains the classical limit $\mu$). These statements neither prescribe an entropy for the singular trajectories nor exclude a common lower growth order at a fixed time.

\begin{corollary}[Exact range and oscillation, proved in Section~\ref{range}]\label{summary}
In the time regime of \eqref{early}, the interval $[0,D]$ is the full set of attainable limits even when arbitrary pure product families with the given Gaussian limit are allowed. At fixed times there is one norm-continuous product family for which the upper and lower limits of the normalized entropy differ by at least $Ds(t)$ simultaneously for every $t\ne0$ and every cut.
\end{corollary}

\medskip
\noindent\textbf{Proof map.}
Sections~\ref{smooth}--\ref{schatten} prove the upper bound~\eqref{cap} and Lemma~\ref{control}. Section~\ref{phase} proves the finite random-phase inequality (Lemma~\ref{mix}). Sections~\ref{flow}--\ref{assembly} combine classical tidal spreading, quadratic wave packets \cite{Hag80,CR12}, and concentration to prove Theorem~\ref{sep} and complete Theorem~\ref{capacity}. Section~\ref{range} proves Corollary~\ref{summary}. We use standard foundations of Fourier analysis, self-adjoint operators, finite-dimensional ODEs, and probability; all problem-specific estimates are derived below.

\section{Removing very short, long, and fast encounters}\label{smooth}
Dilation $x=h^2 y$ turns $H_h$ into $h^{-2}H_1$. It is a product unitary. In this and the next two sections take $h=1$, with a time horizon $T\ge0$. Denote the free evolution by $U_0(s)=\exp(\ii s\Delta/2)$ in these sections only. Constants may depend on the physical system. A polynomial bound in $X\ge1$ means at most $CX^C$, allowing changes in $C$.

For a pair use orthogonal center and relative coordinates, with relative vector
$r=(\sqrt{m_j}x_i-\sqrt{m_i}x_j)/\sqrt{m_i+m_j}$. Its potential is $-c/|r|$, $c>0$. Integration by parts against $\operatorname{div}(r/|r|)=(d-1)/|r|$ gives
\[
 \int |r|^{-1}|f|^2\le \frac{2}{d-1}\norm{f}_2\norm{\nabla_r f}_2.
\]
Thus the quadratic form on $H^1(\R^{dN})$ is closed and bounded below, with $H_h\ge-C h^{-2}$, defining $H_h$ uniquely as a self-adjoint operator in both $d=2$ and $d=3$. For $d=3$ it agrees with the operator sum on $H^2$. Indeed, integrating $\operatorname{div}(r/|r|^2)=|r|^{-2}$ against $|f|^2$, first off a small ball and then letting its radius tend to zero, gives $\||r|^{-1}f\|_2\le2\|\nabla_rf\|_2$ by Cauchy--Schwarz and density. With $K_h=-h^2\Delta/2$, the Fourier transform gives $\|V(K_h+b)^{-1}\|\le C/(h\sqrt b)<1$ for large $b$ at fixed $h$. By the Neumann series $K_h+V+b$ maps $H^2$ onto $L^2$. Integration by parts shows that the shifted form operator, which is injective, extends it, so the two coincide. We make no such claim for $d=2$. Bounded truncations deleting $|r|<\eta$ converge in form norm as $\eta\downarrow0$. Indeed H\"older on the ball and the $H^1(\R^d)\to L^6(\R^d)$ Sobolev bound in each relative slice give a factor $\||r|^{-1}\one_{|r|<\eta}\|_{3/2}=o(1)$. One can then integrate over the other variables. In particular their propagators converge strongly at fixed times, by the spectral theorem (invert the shifted forms first, then approximate the exponential on bounded spectral intervals).

Let $P_K$ be a smooth real Fourier multiplier in $r$ equal to one on $|\xi|\le K$ and zero on $|\xi|\ge 2K$, obtained by rescaling a fixed radial cutoff valued in $[0,1]$.
\begin{lemma}\label{cut}
For $0<\rho<1<R$ and $K>1$, replace every pair potential by
\[
  -cP_K W P_K,\qquad W=|r|^{-1}\one_{\rho\le |r|\le R}.
\]
The change in the evolution, in Hilbert space operator norm for $|s|\le T$, is at most
\begin{equation}\label{err}
 C(1+T)\left(\rho^{1/2}+R^{-1}+\rho^{-1/4}\sqrt{R/K}\right).
\end{equation}
\end{lemma}
\begin{proof}
Here are the free estimates, with the unmentioned coordinates treated as spectators. For any interval $I$ of length $\delta\le1$,
\begin{align}
 \|\one_{|r|\le R}(1-P_K)U_0(\cdot)f\|_{L^2(\R_s;L^2)}
    &\le C\sqrt{R/K}\,\|f\|_2,\label{fast}\\
 \||r|^{-\gamma}U_0(\cdot)f\|_{L^2(I;L^2)}
    &\le C_\gamma \delta^{(1-\gamma)/2}\|f\|_2,\qquad 0<\gamma<1.\label{weighted}
\end{align}
To see this, majorize the ball indicator by $\ee\exp(-|r|^2/R^2)$, Fourier transform in $r$, and apply Plancherel in time with frequency $k^2/2$ for $k=|\xi|$. Up to a dimensional constant, the squared space-time norm without the momentum cutoff is bounded by
\[
 \int_0^\infty k^{2d-3}R^d\!
 \iint_{S^{d-1}\times S^{d-1}}\!
 |\widehat f(k\omega)\widehat f(k\theta)|
 \ee^{-R^2k^2|\omega-\theta|^2/4}\,\dd\omega\,\dd\theta\,\dd k.
\]
The other free operators cancel in the spatial norm. Polar-angle integration bounds the angular row integral by $O(\min(1,(Rk)^{1-d}))$. By $2uv\le u^2+v^2$, the multiplier relative to $k^{d-1}\dd k$ is bounded by $C\min(R^d k^{d-2},R/k)$. This is at most $CR^2$ and gives \eqref{fast} above $K$. On $I$ the trivial squared bound is $\delta$. Summing $C R^{-2\gamma}\min(\delta,R^2)$ over dyadic radii gives \eqref{weighted}. Inserting a contraction commuting with the free evolution on the input preserves the estimates.

Work first with bounded potentials obtained by deleting $|r|<\eta<\rho$ in the original. Both evolutions have interactions of the form $-\sum_j A_j^*A_j$, where $A_j$ is a truncated $\sqrt{c/|r|}$ or $\sqrt{cW}P_K$. Its free bound on $I$ is $C\delta^{1/4}$. We explain why the same estimates, up to constants, hold for the perturbed evolutions on intervals of a fixed small length.

Let $B$ be bounded, or let $B=\varpi(r)P$ with a multiplication operator $\varpi$ on its natural domain and $P=I$ or $P=P_K$. If $B$ has free bound $b\delta^\nu$ on all such intervals, $\nu\ge0$, then
\[
 \left\| B\int_{\inf I}^s U_0(s-v)A_j^* F(v)\,\dd v\right\|_{L^2(I;L^2)}
 \le C b\delta^{\nu+1/4}\|F\|_{L^2(I;L^2)}.
\]
Bisect $I$ repeatedly. Pair the left child in $v$ with the right child in $s$ at each node. These rectangles partition $v<s$ up to null sets. At each generation the inputs and outputs have disjoint supports. On a rectangle of side $\ell$ factor $U_0(s-v)=U_0(s)U_0(-v)$ and use the free bound and the adjoint free bound to get $Cb\ell^{\nu+1/4}$. Sum the geometric series. For bounded $B$ and $A_j$, the partial sums over generations converge pointwise in $L^2(\R^{dN})$ at every non-dyadic (hence almost every) $s\in I$ to $B\int_{\inf I}^s U_0(s-v)A_j^* F(v)\,\dd v$ by Bochner dominated convergence, identifying the $L^2(I;L^2)$ limit with the Volterra integral; for unbounded $B=\varpi(r)P$ replace $|\varpi|$ by $\min(|\varpi|,n)$ with the same phase. The free bounds persist. Monotone convergence of the squared norms as $n\to\infty$ puts the output in the domain of $\varpi$ for almost every $s$ and gives the estimate.

Apply this to the Duhamel formula first with $B=A_i$. The term in $\sum_j\|A_j u\|_{L^2(I;L^2)}$ has coefficient $C\delta^{1/2}$ and is absorbed for small fixed $\delta$. The sum is at most $C\delta^{1/4}$ for unit initial norm. Applying the formula again yields $Cb\delta^\nu$ for every indicated $B$. Since the cutoff in $P_K$ is radial (hence even), complex-conjugation time reversal preserves both Hamiltonians and gives the backward estimate.

Finally pair the difference of the propagators against two unit vectors. Duhamel puts one evolution on either side of the potential difference. On a short interval the near part costs $C\rho^{1/2}$ by $|r|^{-1}\le \rho^{1/2}|r|^{-3/2}$ there and \eqref{weighted} with $\gamma=3/4$ on both sides. The far part costs $C/R$. Write
\[
 W-P_K W P_K=(1-P_K)W+P_K W(1-P_K).
\]
Use \eqref{fast} on the high frequency side and $W\le \rho^{-1/4}|r|^{-3/4}$ on the other, with or without $P_K$ on its input. Cauchy--Schwarz in time gives the last term of \eqref{err}. Telescope the short intervals using unitarity, then let $\eta\downarrow0$.
\end{proof}

\section{A polynomial approximation across every cut}
Identify a bipartite vector with its coefficient matrix in orthonormal bases, acting from the conjugate of the second space to the first. Its Schatten norms are denoted by $\|\cdot\|_{\sch p}$. In particular $\sch 2$ is the Hilbert norm and $\sch 1$ sums the Schmidt coefficients. A local contraction on either side contracts both norms.

\begin{lemma}\label{approx}
For $|s|\le T$, $0<\epsilon<1$, the propagator $U_1(s)$ has a linear approximant $M$ with
\[
 \|U_1(s)-M\|_{\sch 2\to\sch 2}\le\epsilon,\qquad
 \|M\|_{\sch 1\to\sch 1}\le C((2+T)/\epsilon)^C .
\]
Both statements hold after tensoring with identities on any two local ancillas.
\end{lemma}
\begin{proof}
Put $X=C_*(2+T)/\epsilon$ with $C_*$ large. Lemma~\ref{cut} with $\rho=X^{-2},R=X,K=X^4$ spends at most $\epsilon/3$. Work in the free interaction picture. The omitted free unitary is local. The remaining bounded pair generators are $B_{ij}(v)=-c U_0(-v)P_K W P_K U_0(v)$ on the two particles. Since $U_0$ commutes with $P_K$ and $-\Delta_r P_K$ is bounded (norm at most $4K^2$), $v\mapsto B_{ij}(v)$ is norm-smooth and uniformly bounded (norm at most $c/\rho$), and orthogonality across cubes preserves norm-smoothness and the same bound for the cube-restricted and compressed generators below; hence all time-ordered propagators exist uniquely, are unitary, and satisfy Duhamel's formula.

\smallskip\noindent\textbf{A localized kernel.}
For one particle use the isometry
\[
 (Jf)(z)=\ip{g_z}{f},\qquad g_{x,p}(y)=\pi^{-d/4}\exp(-|y-x|^2/2+\ii p\cdot(y-x))
\]
into $L^2(\R^{2d},\dd x\,\dd p/(2\pi)^d)$, by Plancherel. Conjugate each pair generator by $J_i\otimes J_j$ and its adjoint, leaving identity on all other factors. On the image of $J^{\otimes N}$ the new evolution intertwines the old one exactly. Use the physical labels $(x_i/\sqrt{m_i},p_i/\sqrt{m_i})$ for distances and cubes, retaining the original measure.

For the enlarged pair kernel $K_v(z_i,z_j;z'_i,z'_j)$, let $D_z$ be the diameter of these four physical labels. The absolute row and column integrals of $(1+D_z)|K_v|$ are bounded by $M_0=\poly(X)$ uniformly in $|v|\le T$. Here is the verification. The orthogonal change to center and relative variables takes the coherent states to products of the same form. With $z_+,z_-$ the center and relative phase labels in the orthogonal coordinates, the kernel is bounded by
\[
 C\rho^{-1}\ee^{-|z_+-z'_+|^2/4} b(z_-)b(z'_-),\qquad
 b(x,p)=\|\one_{|r|\le R}P_K U_0(v) g_{x,p}\|_2
\]
using the relative free evolution in $b$. For each fixed $n$,
$b(x,p)\le C_n X^{C_n}(1+|x|+|p|)^{-n}$.
Indeed the Fourier integral has phase $(r-x)\cdot\xi$ and amplitude a constant times
$\chi(\xi/K)\ee^{-\ii v|\xi|^2/2}\ee^{-|\xi-p|^2/2}$.
Differentiating in $\xi$ costs only polynomial factors on $|\xi|\le2K$, and the Gaussian absorbs every power of $|p|$ beyond $4K$. Integrate by parts and use $|r|\le R$. The diameter is at most $C(|z_-|+|z'_-|+|z_+-z'_+|)$ since relative coordinates measure physical differences. Taking $n>2d+2$ proves the assertion.

\smallskip\noindent\textbf{A common random partition.}
Partition the physical label space into cubes of side $P\ge1$ with one common shift in $[0,P)^{2d}$ for all particles. Take the shift uniformly on a grid of $n$ choices per direction. In each pair kernel keep entries only when all four labels belong to one cube. A fixed entry is deleted with probability at most $C(D_z/P+1/n)$ by counting boundaries. For the deleted operator $F$ and a fixed vector $w$,
\[
 \E\|Fw\|^2\le C M_0^2(P^{-1}+n^{-1})\|w\|^2 .
\]
Indeed apply weighted Cauchy--Schwarz in each row with weight the absolute kernel, then average the remaining integral and use the column estimate. Spectator variables integrate out. Apply Duhamel with the unmodified trajectory on the input side of $F$. That trajectory is independent of the shift. The modified propagator on the other side is unitary. After averaging, the Hilbert operator norm error is at most $C T M_0(P^{-1}+n^{-1})^{1/2}$. Choose $P,n$ polynomial in $X$ to make this at most $\epsilon/3$. Only the average needs to approximate in operator norm.

\smallskip\noindent\textbf{Finitely many modes in each cube.}
For each particle and cube $Q$ let $E_{i,Q}$ project onto the left singular vectors of $\one_Q J_i$ with singular value $>\delta$. Since the squared Hilbert--Schmidt norm is the phase volume of $Q$ in our measure,
\[
 \rank E_{i,Q}\le r_*=C P^{2d}\delta^{-2},\qquad
 \|(\one_Q-E_{i,Q})J_i\|\le\delta.
\]
In each retained block compress the generator on both sides to $E_{i,Q}\otimes E_{j,Q}$. A telescoping of the four factors $\one_Q J_i,\one_Q J_j$ and their adjoints costs at most $4c\delta/\rho$ in norm. Different cubes have orthogonal domains and ranges for a given pair. Choosing $\delta^{-1}$ polynomial in $X$ spends the remaining $\epsilon/3$ by Duhamel. The enlarged dynamics now preserves every particle's active cube label, including a single inactive sector on which that particle does not interact.

\smallskip\noindent\textbf{Summing over infinitely many cubes.}
Fix a shift. For each nonempty subset $F$ of particles let $V_F$ be the compressed evolution using just its internal pairs, acting on those particles. Define operators $C_F$ recursively by
\begin{equation}\label{partition}
 V_F=\sum_{\pi\text{ partition of }F}\ \bigotimes_{D'\in\pi} C_{D'}.
\end{equation}
Singletons have $C_F=I$. All these operators have Hilbert operator norm bounded in terms of $N$ alone, by induction. For $|F|\ge2$, $C_F$ vanishes unless every member is active in the same cube. Indeed on any other label sector the evolution factors over the distinct active cubes and isolated inactive particles, since their generators act on disjoint factors. Expanding each factor by \eqref{partition} gives exactly the proper partitions that can survive by induction. Subtraction proves the claim.

A factor supported on one side of the cut costs only its Hilbert operator norm on $\sch 1$. For a crossing $F$, test on a product $u\otimes v$ across the cut, allowing every remaining space as a local ancilla. Project the participating particles on each side to their active spaces in $Q$, obtaining $u_Q,v_Q$. Each side uses at most $r_*^{|F|}$ independent ancilla vectors, by expansion in its participating particle basis. After $C_F$ acts in this sector the Schmidt rank is at most $r_*^{2|F|}$ and the Hilbert norm is at most $C_N\|u_Q\|\|v_Q\|$. Thus
\[
 \|C_F(u\otimes v)\|_{\sch 1}
 \le C_N r_*^{|F|}\sum_Q \|u_Q\|\|v_Q\|
 \le C_N r_*^{|F|}\|u\|\|v\|.
\]
The last step uses orthogonality on \emph{both} sides. Schmidt expansion extends the estimate to $\sch 1$. Compose the factors in each partition, sum over the finitely many partitions, and average the shifts. Applying the local isometries at input, their adjoints at output, and restoring the free evolution finishes the proof.
\end{proof}

\section{From approximation to entropy}\label{schatten}
We record the interpolation rule used below (twice in this section and once in Section~\ref{phase}). For a linear map $\mathcal T$ between finite families of matrices (possibly of different finite cardinalities) with norms
$\|X\|_p=(\sum_j w_j\Tr|X_j|^p)^{1/p}$ on inputs and $\|Y\|_p=(\sum_k v_k\Tr|Y_k|^p)^{1/p}$ on outputs (including the usual operator-norm convention at infinity), bounds $M_0,M_1>0$ at $1\le p_0,p_1\le\infty$ imply the bound $M_0^{1-\theta}M_1^\theta$ at $1/p=(1-\theta)/p_0+\theta/p_1$, where $w_j,v_k>0$, $p_0\ne p_1$, and $\theta\in(0,1)$ (the degenerate cases being trivial). For clarity, normalize a test input $X$ and dual output $Y$ to norm one at $p,p'\in(1,\infty)$ respectively. In the weighted trace pairing $\sum_k v_k\Tr(Y_k^*(\mathcal T X)_k)$, replace each input polar form $U_j|X_j|$ by
$U_j|X_j|^{p((1-z)/p_0+z/p_1)}$ and each dual adjoint $|Y_k|V_k^*$ by
$|Y_k|^{p'((1-z)/p_0'+z/p_1')}V_k^*$, using zero on kernels. The endpoint norms on each boundary line are at most one. Trace H\"older and the three-lines inequality give the claim by duality. The latter scalar inequality follows from the maximum principle on rectangles after multiplying by $M_0^{z-1}M_1^{-z}\exp(\eta(z^2-1))$ and sending the height to infinity, then $\eta\downarrow0$. Finite input and output compressions give the infinite-dimensional version by density and duality. Trace H\"older here follows by expanding both singular decompositions, using the doubly substochastic matrix of absolute products of basis overlaps and scalar H\"older.

Take the approximants in Lemma~\ref{approx} at errors $2^{-j}$, $j\ge1$. The first approximant followed by consecutive differences sums to $U_1(s)$ in Hilbert operator norm. The $j$th term has $\sch 2$ operator norm $\le C2^{-j}$ and $\sch 1$ operator norm $\le C(2+T)^k 2^{kj}$ for fixed $k$. Interpolating with weight $0<\theta<1/(k+1)$ on the latter makes the bounds summable. Consequently, for a fixed $1<p_*<2$,
\begin{equation}\label{renyi}
 \|U_1(s)\|_{\sch{p_*}\to\sch{p_*}}\le C(2+T)^C .
\end{equation}
The same holds at $p_*'=p_* /(p_*-1)>2$ by applying duality to $U_1(-s)$. Interpolation from the unit norm at $2$ to $p_*'$ gives, for $2<p<p_*'$,
\[
 |\log\|U_1(s)\psi\|_{\sch p}-\log\|\psi\|_{\sch p}|
 \le C(p-2)\log(2+T).
\]
Use the inverse for the other direction. For a unit vector with squared Schmidt weights $\lambda_j$ the right derivative at $p=2$ of $p^{-1}\log\sum_j\lambda_j^{p/2}$ is $-S_A/4$, allowing $-\infty$, by monotone convergence of the difference quotients of $1-\lambda_j^{(p-2)/2}$. This proves \eqref{cap}, including finiteness. The right derivative avoids assuming any extra summability for the initial vector.

\begin{lemma}[Uniform control for product inputs]\label{control}
On each bounded physical time interval and for small $h$, outputs of product inputs obey
\[
 \sum_j\lambda_j\log^2(1/\lambda_j)\le C L^2,\qquad
 |S_A(\phi)-S_A(\psi)|\le C L\|\phi-\psi\|_2
\]
for any two such outputs, possibly at different times. For fixed bounded intervals the leading constant can be chosen independently of the interval once $h$ is sufficiently small. For each fixed $h_0\in(0,\ee^{-1})$ the same proof gives both bounds at $h=h_0$, with a constant that may depend on $h_0$ and on the time interval.
\end{lemma}
\begin{proof}
By \eqref{renyi} and dilation, $\sum\lambda_j^{p_*/2}\le\exp(CL)$ since the input Schmidt norm is one. Thus under the probability weights $\lambda_j$, the tail above $y$ of $\log(1/\lambda_j)$ is at most $\min(1,\exp(CL-(1-p_*/2)y))$. Integration proves the moment estimate.

The decreasing singular value lists $s_j,s'_j$ have $\ell^2$ distance bounded by the Hilbert distance of the vectors. Indeed their scalar product dominates the absolute vector inner product by the doubly substochastic overlap argument and decreasing rearrangement (sum over upper level sets). The derivative of $-s^2\log s^2$ on $[0,1]$ has absolute value at most $4s(1+|\log s|)$, an increasing majorant. Apply the mean value inequality entrywise and Cauchy--Schwarz using the moment estimate.
\end{proof}

For the product-input outputs of Lemma~\ref{control} we will also use the following consequence. Write $P_r(\psi)=\sum_{j\le r}\lambda_j$, the largest squared projection on an $r$-dimensional subspace of one side, by diagonalizing the marginal. Then for $\eta=1-P_r$,
\begin{equation}\label{enttail}
 (1-P_r)\log r\ \le S_A\ \le\log r+1+CL\sqrt{\eta}.
\end{equation}
Indeed weights after $r$ are at most $1/r$, the head entropy is at most $\log r+1$, and the tail is controlled by Lemma~\ref{control}. We use these estimates at different ranks for the two directions.

\section{What a random phase can cost}\label{phase}
The next inequality is the reason the classical singular set can be left completely untreated.

\begin{lemma}[Phase average]\label{mix}
Let $\xi_j$ be finitely many orthonormal bipartite unit vectors of finite entropy, $w_j>0$, $\sum_jw_j=1$, and let $\zeta_j$ be independent uniform cube roots of unity. For $\xi=\sum_j\sqrt{w_j}\zeta_j\xi_j$,
\begin{equation}\label{mixeq}
 \sum_jw_j S_A(\xi_j)-\log 2
 \ \le\ \E S_A(\xi)\ \le\
 \sum_jw_j S_A(\xi_j)+H(w),
\end{equation}
where $H(w)=-\sum w_j\log w_j$.
\end{lemma}
\begin{proof}
The entropy of a mixture of density matrices lies between their mean entropy and that mean plus the mixing entropy. For the first inequality use the eigenbasis of the mixture, scalar concavity, and the fact that taking a diagonal can only raise entropy by Jensen applied to the squared basis overlaps. For the second, expand each density matrix in eigenvectors. The Gram matrix of the resulting weighted vectors has the same nonzero spectrum as the mixture and diagonal the list of weights times eigenvalues. Taking its diagonal gives the upper bound. These arguments also work with countably many eigenvalues. The expected marginal of $\xi$ is the mixture of the marginals, which proves the upper bound in \eqref{mixeq}.

For the other direction let $X_j$ be arbitrary coefficient matrices ($1\le j\le n$) and $Y(\zeta)=\sum_j\sqrt{w_j}\zeta_j X_j$ for $\zeta\in\mu_3^n$. The map $(X_j)_{j=1}^n\mapsto (Y(\zeta))_{\zeta\in\mu_3^n}$ preserves the weighted squared Hilbert norm in expectation. At the fourth power, phase matching gives
\[
 \E\Tr|Y|^4\le
 \Tr\Big[\Big(\sum_j w_j X_j^*X_j\Big)^2\Big]+
 \Tr\Big[\Big(\sum_j w_j X_jX_j^*\Big)^2\Big]
 \le 2\sum_jw_j\Tr|X_j|^4 .
\]
Indeed the two matchings count the all-equal index twice, and squared Hilbert--Schmidt norm is convex. Applying the interpolation rule of Section~\ref{schatten} to $(X_j)_{j=1}^n\mapsto (Y(\zeta))_{\zeta\in\mu_3^n}$ with input weights $w_j$, uniform output weights $3^{-n}$, endpoints $p_0=2$ ($M_0=1$) and $p_1=4$ ($M_1=2^{1/4}$), and $\theta=2(q-1)/q$ (passing to infinite Schmidt rank by finite-rank compressions converging in $\sch 2\hookrightarrow\sch{2q}$) gives
\[
 \E\Tr|Y|^{2q}\le 2^{q-1}\sum_j w_j\Tr|X_j|^{2q},\qquad 1\le q\le2 .
\]
For the matrices of $\xi_j$, every output has unit Hilbert norm by orthogonality. Equality holds at $q=1$. Rewriting the inequality in terms of the difference quotients $(1-\lambda_k^{q-1})/(q-1)$ and sending $q\downarrow 1$ by monotone convergence (as in Section~\ref{schatten}) gives the lower bound.
\end{proof}

\begin{remark}[What fails for independent signs, and prior work]
The fourth-moment algebra in the proof of Lemma~\ref{mix} is known for independent phases on the circle \cite{HM07,NTM12}; see also \cite{LP86,Buchholz01}. Interpolating to $q\in[1,2]$ and differentiating at $q=1^+$ turns it into a dimension- and cardinality-independent average counterweight to deterministic superposition bounds \cite{LPS06,Gour07,GR08}. Cube roots of unity suffice, and so do independent uniform phases on the circle. Independent fair signs do not suffice for the constant $\log2$. They allow the extra pairing $\overline{\zeta_i}^2\zeta_j^2=1$ for $i\ne j$, and both the factor-two estimate and the entropy bound can fail. For an example let $\mathsf H$ be a real Hadamard matrix of order $n\ge4$, and put $X_j=n^{-1/2}\operatorname{diag}(\mathsf H_{j1},\dots,\mathsf H_{jn})$ and $w_j=1/n$. Row orthogonality makes the $X_j$ orthonormal. For independent fair signs $\epsilon_j$ let $Z=n^{-1/2}\sum_j\epsilon_j$. Each diagonal probability of $\sum_j\sqrt{w_j}\epsilon_jX_j$ has the law of $Z^2/n$. Hence the ratio of $\E\Tr|Y|^4$ to $\sum_jw_j\Tr|X_j|^4$ is $\E Z^4=3-2/n>2$, and the mean entropy loss is $\E[Z^2\log Z^2]$, with zero contribution at $Z=0$. This loss equals $\log2$ for $n=4$. For $n=8$ it is
\[
 2^{-8}\sum_{k=0}^{8}\binom8k\frac{(2k-8)^2}{8}\log\frac{(2k-8)^2}{8}
 =\frac{2\log2+9\log3}{16}=0.7046\ldots>\log2,
\]
because $3^9>2^{14}$. As $n\to\infty$ along Hadamard orders, $Z$ converges in law to a standard normal variable $Z_\infty$, and the bounded fourth moments make $Z^2\log Z^2$ uniformly integrable. Differentiating $\E|Z_\infty|^{2s}=2^s\Gamma(s+1/2)/\sqrt\pi$ at $s=1$ gives the limit $2-\gamma-\log2\approx0.7296$, where $\gamma$ is Euler's constant. The entanglement of typical superpositions of random states is a different question, studied in \cite{QHK26,KQHU26}.
\end{remark}

In a product of $N$ local superpositions the joint phases are dependent. We apply Lemma~\ref{mix} to the evolved vectors one particle at a time, holding the other inputs fixed. Orthogonality is then exact. The total possible loss is $N\log 2$, independent of the number of summands.

\section{Classical spreading across a cut}\label{flow}
A similar block argument, for arbitrary masses in three dimensions, is in Part~VI, Section~3 of \cite{RT27}. The two-body orders $|t|$ and $|t|^3$ behind \eqref{normal} also appear in Part~V, Section~13 there. We give a self-contained proof.

For the next calculation use position and velocity coordinates. Linear mass rescaling has no effect on invertibility. For any two equally sized sets of labels $I,J$, consider the square derivative from the initial phase variables of $J$ to the final phase variables of $I$. Denote it by $M_{I,J}(t,z)$.

\begin{lemma}\label{minor}
At each fixed $t\ne0$ all these derivatives are invertible for almost every launch regular through $t$. There is also a full-measure set of collision-free launches, each with its own neighborhood and its own range of small times, on which the following stronger local statement holds. Keep the ordinary output for $i\in I\cap J$. For $i\in I\setminus J$ replace the output by
\begin{equation}\label{normal}
 \left(\frac{v_i(t)-v_i(0)}{t},
 \frac{q_i(t)-q_i(0)-t(v_i(t)+v_i(0))/2}{t^3}\right).
\end{equation}
The resulting derivative in the variables $J$ extends continuously to an invertible matrix at $t=0$.
\end{lemma}
\begin{proof}
Write $\dot q=v$, $\dot v=F(q)$, and $H=DF$. On the collision-free domain, the exact integral Taylor representations
\begin{align*}
 \frac{v_i(t)-v_i(0)}{t}
   &=\int_0^1 F_i(q(\tau t))\,\dd\tau,\\
 \frac{q_i(t)-q_i(0)-t(v_i(t)+v_i(0))/2}{t^3}
   &=-\frac12\int_0^1\tau(1-\tau)\big(H(q(\tau t))v(\tau t)\big)_i\,\dd\tau
\end{align*}
show that \eqref{normal} is jointly smooth across $t=0$, with limits $(F_i,-(Hv)_i/12)$ as $t\to 0$; hence its derivative in the variables $J$ extends continuously to $t=0$ and equals the $z_J$-derivative of the limit. At $t=0$ the common labels $I\cap J$ give an identity block and no dependence on $J\setminus I$. Ordering the remaining rows by $(F_i)_{i\in I\setminus J}$ then $(-(Hv)_i/12)_{i\in I\setminus J}$ and the remaining columns by $(q_j)_{j\in J\setminus I}$ then $(v_j)_{j\in J\setminus I}$, the $(I\setminus J,J\setminus I)$ submatrix is block lower-triangular (since $F$ is independent of $v$, its upper-right block vanishes, while its lower-left block $-\frac{1}{12}\partial_{q_{J\setminus I}}(Hv)_{I\setminus J}$ is in general nonzero) with diagonal blocks $H_{I\setminus J,J\setminus I}$ and $-H_{I\setminus J,J\setminus I}/12$.

For disjoint row and column sets of equal size, this tidal matrix is generically invertible. Its off-diagonal particle blocks are
\[
 H_{ij}=G m_j|q_j-q_i|^{-3}(I_d-3ee^{\mathsf T}),\qquad
 e=(q_j-q_i)/|q_j-q_i|.
\]
Pair the two sets bijectively, bring each pair to separation $\epsilon$, and keep their centers and the remaining particles apart. Multiplication by $\epsilon^3$ gives an invertible block diagonal limit after a permutation. The determinant is real analytic on the connected configuration space $\mathcal C_N\subset\R^{dN}$ of distinct labeled points ($d\ge2$ permits moving one point at a time around a finite set). A nonzero real analytic function on a connected open set has null zero set. Indeed at each zero some finite directional derivative is nonzero, by power series continuation. In a small box the derivative keeps its sign, so Rolle's theorem on parallel lines and Fubini suffice, followed by a countable cover. Intersect over the finite list.

For such a launch, the ordinary minors are nonzero for all sufficiently small nonzero $t$, since for fixed inputs outside $J$ the output transformations are invertible. They are analytic in time on the regular interval. This follows locally by Picard iteration on a small complex time disc, using a holomorphic branch of the force near a regular point, also for the variational equations. Their zero times are discrete. To pass from almost every time to each fixed time use the Newtonian scaling symmetry
\begin{equation}\label{scaling}
 S_\lambda(q,v)=(\lambda q,\lambda^{-1/2}v),\qquad
 \Phi_t S_\lambda=S_\lambda\Phi_{t\lambda^{-3/2}}.
\end{equation}
Because $S_\lambda$ acts particlewise, $M_{I,J}(t,S_\lambda z)=S_{\lambda,I}M_{I,J}(t\lambda^{-3/2},z)S_{\lambda,J}^{-1}$ preserves invertibility, and for fixed $t$ the exceptional set where $\det M_{I,J}(t,z)=0$ is relatively closed in the open regular domain, hence Borel measurable. For almost every $z$ the exceptional $\lambda\in[1,2]$ are null. Fubini and the invertible change $z\mapsto S_\lambda z$ give the claim for fixed $t$.

More precisely, let $(T_-(z),T_+(z))$ be the maximal open interval on which the smooth collision-free solution $\Phi_u(z)$ exists (thus automatically terminating at either a collision or any non-collision singularity). By continuous dependence of ODEs, the maximal regular domain $\{(t,z):T_-(z)<t<T_+(z)\}$ is open in $\R\times(\mathcal C_N\times\R^{dN})$, so the sets $\{T_+>a\}$ and $\{T_-<-a\}$ are open for every $a\ge0$; hence $T_\pm$ are Borel measurable, and $s(t)$ is right-continuous on $(0,\infty)$ and left-continuous on $(-\infty,0)$. Under $S_\lambda$ we have $T_\pm(S_\lambda z)=\lambda^{3/2}T_\pm(z)$, so no finite nonzero endpoint has a $\mu$-atom by Fubini, which proves continuity of $s$ on $\R\setminus\{0\}$. At $t=0$, every collision-free launch satisfies $T_-(z)<0<T_+(z)$ and the collision set is $\mu$-null, so monotone exhaustion of the regular domain as $t\to0$ gives $\lim_{t\to0}s(t)=\mu(\mathcal C_N\times\R^{dN})=1=s(0)$. Positivity of $s(t)$ for every $t$ follows by dilating one regular launch via $S_\lambda$ and using openness together with full support of $\mu$.
\end{proof}

On a sufficiently small product box about any good point the relevant square maps have uniform inverse Lipschitz bounds in the selected inputs, with the other inputs fixed. Indeed choose the derivative within half the least singular value of its central matrix in operator norm, and integrate on segments. These bounds persist for nearby times. For \eqref{normal} they persist down to zero. On compact subsets of good points finitely many such neighborhoods suffice.

\section{Product preparations with a common classical limit}\label{grid}
For $n$ spatial coordinates write
\[
 g^h_{x,p}(y)=(\pi h)^{-n/4}
 \exp\!\left(-\frac{|y-x|^2}{2h}+\frac{\ii}{h}p\cdot(y-x)\right).
\]
The Husimi probability of $u$ is $|\ip{g_z^h}{u}|^2\dd z/(2\pi h)^n$ by Plancherel, for $\|u\|_2=1$.

\paragraph{Boxes and packets.}
In the $2d$ independent Gaussian quantile coordinates of each particle divide $(0,1)^{2d}$ into $M=k^{2d}$ equal cubes, $k=\lceil L\rceil$. Each corresponds to a phase box of probability $1/M$. In each cube put a centered regular grid of $n_h$ points per axis, where $n_h$ is the largest power of two at most $h^{-1/2}L^{-3}$, for sufficiently small $h$. Put $R_h=n_h^{2d}$. Then
\begin{equation}\label{sizes}
 \log R_h=dL+O(\log L),\qquad
 \min_{z\ne z'}|z-z'|\ge c\sqrt h\, L^2
\end{equation}
over each particle's entire grid in mass coordinates. Indeed the inverse Gaussian distribution function has derivative bounded below by a positive constant. The largest center norm is $O(\sqrt L)$ by the Gaussian tail estimate. A full box is a product of $N$ one-particle boxes.

Replace the coherent states at all centers of each particle by orthonormal vectors $e_z$ using the inverse square root of their Gram matrix. The absolute overlaps are $\exp(-|z-z'|^2/(4h))$. There are only polynomially many centers in $1/h$, so the Gram matrix differs from the identity by $O(h^m)$ in row-sum and operator norm for every $m$. The binomial series gives the same bound for the correction. Thus $e_z=g_z^h+O(h^m)$ in Hilbert norm for every $m$. This orthonormalization is fixed before sampling.

\paragraph{Profiles.}
In each box for each particle independently, take a uniform permutation of the $R_h$ labels with independent uniform cube-root phases. For particle $i$ use the first
\[
 r_i=2^{\lfloor(\beta_i/d)\log_2 R_h\rfloor}
\]
labels per box. Give each retained $e_z$ its phase times $(Mr_i)^{-1/2}$, sum for each particle, and take the product over particles. Different profiles use prefixes of the same lists. Every outcome is a normalized pure product.

Every outcome has the asserted classical limit. For one particle, before multiplying by the two coefficients, the integral of the absolute product of two normalized Husimi amplitudes against $\dd z/(2\pi h)^d$ is $\int|\ip{g_z^h}{g_{z_1}^h}|\,|\ip{g_z^h}{g_{z_2}^h}|\,\dd z/(2\pi h)^d=\exp(-|z_1-z_2|^2/(8h))$ by Gaussian integration. The total off-diagonal contribution vanishes, and so does the Gram correction (since replacing $e_z$ by $g_z^h$ shifts the unit vector by $O(\sqrt{Mr_i}\,h^m)$ in $L^2$, which transfers to $L^1$ Husimi density error by Cauchy--Schwarz and the Husimi $L^2$-isometry). Each diagonal contribution adds Gaussian noise of covariance $hI$ in phase space. The empirical measure assigns each quantile cube its exact mass. On closed interior quantile cubes uniform continuity gives convergence of the quadratures. Boundary strips have arbitrarily small mass. This proves uniform weak convergence, and the product laws factor.

\paragraph{Two averages needing no classical information.}
Fix a time and a cut. Write $S_\beta(Q)$ for the entropy after evolution of the normalized product restricted at input to one full box $Q$, using only its labels with amplitudes of modulus $r_i^{-1/2}$. Applying additional independent common phases to the lists in each one-particle box leaves the law unchanged. By Lemma~\ref{mix} applied successively to the particles,
\begin{equation}\label{box}
 -N\log 2\ \le\ \E S_A(U_h(t)\psi_h^\beta)-M^{-N}\sum_Q\E S_\beta(Q)
 \ \le\ N\log M .
\end{equation}
For $\beta'\le\beta$, both $r_i$ and $r'_i$ are powers of two with $r'_i\le r_i$, so $r'_i$ divides $r_i$ exactly; divide the $r_i$ entries into $r_i/r'_i$ groups of $r'_i$ consecutive entries. Every group has the same law as the shorter prefix. Multiply each group by an additional independent cube-root phase. Again the law is unchanged. The group vectors are orthogonal, and any fixed choice of one group per particle has the smaller profile's distribution. Thus
\begin{equation}\label{mon}
 -N\log 2\ \le\ \E S_\beta(Q)-\E S_{\beta'}(Q)
 \ \le\ \sum_i\log(r_i/r_i') .
\end{equation}
Both estimates hold for any global unitary giving finite entropies. They apply even to boxes on which nothing is known about the classical trajectories.

\section{Evolution on a regular box}\label{regular}
Consider boxes contained in one of finitely many relatively compact neighborhoods of regular launches, a uniform positive distance from collision along the trajectories up to the observation times. Require the inverse bounds at the end of Section~\ref{flow}, for ordinary outputs away from zero or transformed outputs near zero. Constants may depend on these neighborhoods. We prove
\begin{equation}\label{good}
 \E S_\beta(Q)/L=f_A(\beta)+o(1)
\end{equation}
uniformly for times in bounded intervals away from zero. Near zero we prove the same formula for equal exponents and $|t|\ge h^{a/(4N)}$.

\subsection{Quadratic packets}
For a joint label $z$ let $G_z(t)$ be the quadratic semiclassical Gaussian packet \cite{Hag80,CR12} obtained by replacing $V$ by its quadratic Taylor polynomial along the trajectory from $z$. Then
\begin{equation}\label{packet}
 \left\|U_h(t)\bigotimes_i e_{z_i}-G_z(t)\right\|_2\le C\sqrt h .
\end{equation}
Here are details including the planar singularity. For $n=dN$, write $(X,P)=\Phi_t z$ and solve
\[
 \dot Q_1=Q_2,\quad \dot Q_2=-V''(X)Q_1,\qquad
 Q_1(0)=I,\quad Q_2(0)=\ii I .
\]
Differentiation preserves $Q_1^*Q_2-Q_2^*Q_1=2\ii I$ and $Q_1^{\mathsf T}Q_2-Q_2^{\mathsf T}Q_1=0$. Thus $Q_1$ is invertible, $Z=Q_2Q_1^{-1}$ is symmetric, and $\Im Z=(Q_1^{-1})^*Q_1^{-1}$. On the compact trajectory sets $Z$ is bounded and $\Im Z$ is uniformly positive. With $\dot{\mathcal A}=|P|^2/2-V(X)$, $\mathcal A(0)=0$, the packet
\[
 G_z(t;y)=(\pi h)^{-n/4}(\det Q_1)^{-1/2}
 \exp\!\left(\frac{\ii}{h}\big(\mathcal A+P\cdot(y-X)
      +\tfrac12(y-X)^{\mathsf T}Z(y-X)\big)\right)
\]
has norm one, with continuous square root starting at $1$. Substitution gives the quadratic Schr\"odinger equation since $\dot Z=-V''(X)-Z^2$ and $(\log\det Q_1)'=\Tr Z$.

Cut off the Gaussian smoothly by $\widetilde G_z(u;y)=\chi(y-X(u))G_z(u;y)$, where $\chi\in C_c^\infty(\R^n)$ is supported in a fixed-radius ball about $0$ such that $y\in\operatorname{supp}\chi(\cdot-X(u))$ stays uniformly bounded away from all collision planes along the trajectory, and $\chi\equiv 1$ on the half-ball. For each $u$, $\widetilde G_z(u)\in C_c^\infty(\R^n\setminus\text{collisions})\subset H^2(\R^n)$ and $V$ is smooth on $\operatorname{supp}\widetilde G_z(u)$, so $V\widetilde G_z(u)\in L^2$ and integration by parts gives $q_h(\widetilde G_z(u),\psi)=\ip{(-\frac{h^2}{2}\Delta+V)\widetilde G_z(u)}{\psi}$ for every $\psi\in H^1$; thus $\widetilde G_z(u)\in\operatorname{Dom}(H_h)$ with continuous $H_h\widetilde G_z(u)=(-\frac{h^2}{2}\Delta+V)\widetilde G_z(u)$ in $L^2$ in both $d=2$ and $d=3$ (for the KLMN form-sum Hamiltonian of Section~\ref{smooth}). Differentiating $U_h(-u)\widetilde G_z(u)$ in $L^2$ is therefore legitimate. Both the spatial cutoff derivatives from $-\frac{h^2}{2}\Delta\widetilde G_z$ and the moving-cutoff time derivative $-\ii h\,\dot X(u)\cdot\nabla\chi(y-X(u))G_z(u)$ vanish on the half-ball and have $L^2$ norm $O(h^m)$ for every $m$ by Gaussian decay of $G_z(u)$ on the cutoff annulus. The remaining Taylor error $(V-V_{\mathrm{quad}})\widetilde G_z$ has Hilbert norm at most $C\||y-X|^3 G_z\|_2\le Ch^{3/2}$. Integrating the residual divided by $h$ proves \eqref{packet}, including the negligible endpoint and Gram corrections. The uncut Gaussian need never be multiplied by the singular potential in $L^2$.

Since $\Im Z=(Q_1^{-1})^*Q_1^{-1}>0$, the matrix $Z=Q_2Q_1^{-1}$ is invertible; by $h$-Fourier transformation, the position and $-{\ii}h\nabla$ distributions of $G_z$ are Gaussians centered at $X,P$ with covariances $\frac{h}{2}(\Im Z)^{-1}=\frac{h}{2}Q_1Q_1^*\le ChI$ and $\frac{h}{2}Z^*(\Im Z)^{-1}Z=\frac{h}{2}Q_2Q_2^*\le ChI$, uniformly on the compact trajectory sets. For any subsystem the expectation of its part of $|y-X|^2+|-{\ii}h\nabla-P|^2$ is $O(h)$, and the uncentered expectation is $O(1)$.

Denote the exact evolved normalized box vector by $\Psi$ and put
\[
 R_*=\prod_i r_i,\qquad
 g=R_*^{-1/2}\sum_z\zeta_z G_z,\qquad \zeta_z=\prod_i\zeta_{i,z_i}.
\]
The sum runs over retained joint labels. Distinct joint phases have zero cross expectation, so
\begin{equation}\label{meanerr}
 \E\|\Psi-g\|^2\le Ch .
\end{equation}
This estimate is independent of the number of terms.

\subsection{Upper bound by two rank estimates}
Choose the smaller output side with $D$ spatial coordinates. The oscillator $|y|^2-h^2\Delta$ there has at most $C(1+\Lambda/h)^D$ modes below $\Lambda$. Indeed products of Hermite functions give eigenvalues $h(2\sum n_j+D)$, by applying the raising operators $y_j-h\partial_j$ to the Gaussian. Completeness follows since orthogonality to all polynomials times the Gaussian forces the entire Fourier transform of the Gaussian-weighted function to vanish by its Taylor series. Translation and modulation give the centered version.

Projection to uncentered modes below $L$ has mean squared error $O(1/L)$ on $g$ by phase cancellation and the oscillator expectation. Alternatively span the centered modes below $hL$ separately for each joint label. This space depends on the chosen centers but not the phases. Its projection has the same error bound since each packet has centered expectation $O(h)$. The two dimensions are bounded by $C(1+L/h)^D$ and $C R_*(1+L)^D$. Use the smaller one and \eqref{meanerr}. By the squared triangle inequality the expected discarded mass of the exact state is $o(1)$ at rank $\exp(f_A(\beta)L+O(\log L))$. By \eqref{enttail} and Cauchy--Schwarz this proves the upper bound in \eqref{good}.

\subsection{Lower bound by a swap count}
Sections~5 and~6 of the symmetric supplement to Part~VI in \cite{RT27} also match random phases particle by particle and pass from purity to rank. The profiles, the survival weights, and the count near $t=0$ are treated differently here.

Let $\mathcal S_A$ swap the two copies of side $A$ in the doubled space. The unnormalized purity of $g$ is
\[
 \mathcal P(g)=\Tr\big[(\Tr_B|g\rangle\langle g|)^2\big]
             =\ip{g\otimes g}{\mathcal S_A(g\otimes g)} .
\]
The identity follows by expansion in product bases. We claim
\begin{equation}\label{purity}
 \E\mathcal P(g)\le \exp(-f_A(\beta)L+O(\log L)).
\end{equation}
In the four-packet expansion write $x,y$ for the two bra labels and $u,v$ for the two ket labels. A nonzero phase mean requires $\{x_i,y_i\}=\{u_i,v_i\}$ as multisets for each $i$, since the exponent difference ranges from $-2$ to $2$. Thus $u,v$ are coordinatewise recombinations of $x,y$ with at most $2^N$ choices. For an upper bound take absolute values and count all choices including duplicates. The normalization $R_*^{-2}$ is precisely uniform averaging over independent joint indices $x,y$ in the selected lists.

Put $\sigma=\sqrt h\,L$. Except for an error $C\exp(-cL^2)$ per choice, the overlap requires
\begin{equation}\label{close}
 |\Phi_t^A(u)-\Phi_t^A(y)|\le C\sigma,\qquad
 |\Phi_t^B(u)-\Phi_t^B(x)|\le C\sigma .
\end{equation}
Indeed the ket $u$ after the swap supplies the $A$ coordinates of the second copy and the $B$ coordinates of the first. If a position or momentum component differs by more than $\sigma$ between the paired centers, split that component at the midpoint and use Cauchy--Schwarz on the two half-spaces with the Gaussian tail bound. For momentum use the Fourier representation. Other overlaps have modulus at most one.

Let $J$ be the set where the two list indices differ. The probability of this pattern is at most $\prod_{i\notin J} r_i^{-1}$. Given a possible pattern and a recombination, condition on the centers of $u$. At each $i\in J$ the other center is independent across particles and uniform on the $R_h-1$ remaining master grid points in its box. This is where uniform permutations, even for very short prefixes, are used. Split $J$ into $J_A$ where $y_i$ is the other center and $J_B$ where $x_i$ is the other center. The two tests in \eqref{close} use disjoint sets of fresh variables.

First consider ordinary inverse bounds. For side $C=A,B$ select $\ell_C=\min(|C|,|J_C|)$ fresh input particles and the same number of output particles in $C$. Hold the remaining variables fixed. By the inverse bound the possible selected inputs have diameter $O(\sigma)$. By \eqref{sizes} there is at most one tuple. The probability is at most $(R_h-1)^{-\ell_C}$. The combined exponent in $L$ is at least
\[
 \sum_{i\notin J}\beta_i+d(\ell_A+\ell_B)
 \ \ge\ \sum_{i\notin J}\beta_i+d\min(a,|J|)
 \ \ge\ f_A(\beta),
\]
up to $O(\log L)$ in the log probability, because $\beta_i\le d$. The finite sums over patterns and choices prove \eqref{purity} away from zero time.

\subsection{The shrinking-time count}
For side $C$ put $k_C=|C|$, $j=|J_C\cap C|$, and $l=|J_C\setminus C|$. Choose all $j$ own fresh inputs with their own outputs, then $b=\min(k_C-j,l)$ outside fresh inputs and $b$ further outputs in $C\setminus J_C$. For each of these $b$ further outputs, the initial data belong to $C\setminus J_C$, hence coincide with those of $u$ and cancel in \eqref{normal} when comparing against $u$ (and likewise cancel between any two candidate tuples agreeing on all unselected variables). Thus, for $|t|\le 1$, the allowed transformed widths in \eqref{normal} for each of these $b$ outputs are at most $C\sigma/|t|$ and $C\sigma/|t|^3$ in its two $d$-dimensional blocks, while the own output widths are $O(\sigma)$. Cover this transformed rectangle by at most $C|t|^{-4db}$ cubes of side $\sigma$. Holding all unselected variables fixed (including any unselected fresh inputs outside the $j+b$ chosen ones), the uniform inverse Lipschitz bound for \eqref{normal} between any two candidate tuples in the same cube and the grid spacing \eqref{sizes} allow at most one selected input tuple per cube. Thus the probability is at most
\[
 C|t|^{-4db}(R_h-1)^{-(j+b)} .
\]
For $|t|\ge h^{a/(4N)}$ the exponent, apart from $O(\log L)$ in the logarithm, is at least $d[j+(1-a/N)b]$. Now
\begin{equation}\label{count}
 j+(1-a/N)\min(k_C-j,l)\ \ge\ (a/N)(j+l).
\end{equation}
If the minimum is $l$ use $a/N\le1/2$. Otherwise use $(N-a)k_C\ge a l$, since $k_C\ge a$ and $l\le N-k_C$. Summing over both sides, the exponent for $\beta_i=u_0$ is at least
\[
 (N-|J|)u_0+(da/N)|J|\ \ge\ \min(Nu_0,da).
\]
This proves \eqref{purity} also in the shrinking-time regime. No optimality of the time threshold is asserted.

\paragraph{Converting purity to entropy.}
For any rank-$r$ projection on side $A$, the squared projected norm of $g$ is bounded by $\sqrt{r\mathcal P(g)}$ by Hilbert--Schmidt Cauchy--Schwarz. Hence
\[
 \E P_r(\Psi)\le 2\sqrt{r\,\E\mathcal P(g)}+2\E\|\Psi-g\|^2 .
\]
If $f_A(\beta)L\ge 2\sqrt L$, take $r=\lfloor\exp(f_A(\beta)L-\sqrt L)\rfloor$. The right side tends to zero uniformly. The lower half of \eqref{enttail} proves \eqref{good}. For smaller $f_A(\beta)$ nonnegativity suffices.

\section{Assembly and simultaneous choice}\label{assembly}
\subsection{The regular fraction}
At a fixed $t_0\ne0$, choose a compact subset of the regular domain where all minors are good with measure at least $s(t_0)-\epsilon$, by Lemma~\ref{minor}. Cover it by finitely many neighborhoods as in Section~\ref{regular}. For all $t$ near $t_0$ the same cover works and $|s(t)-s(t_0)|<\epsilon$. For sufficiently small $h$, every full box meeting the compact set lies in one of these neighborhoods, by compactness in the interior of the quantile cube. Call these boxes good. Their total weight $w$ lies between $s(t)-2\epsilon$ and $s(t)$, since all their trajectories are regular. A finite cover in time suffices on any compact set away from zero.

The good boxes contribute $w f_A(\beta)+o(1)$ to the normalized mean by \eqref{good}. On the rest, since each box-restricted input is a pure product state, \eqref{cap} gives $0\le S_\beta(Q)/L\le C\log(2+|t|/h^3)/L=3C+o(1)\le C_0$ uniformly on the compact time set for small $h$ (with $C_0=4C$, or $C_0=3C$ after absorbing the $o(1)$ term into \eqref{level}). For a difference of profiles the good boxes give $w\Delta f+o(1)$, and on every other box \eqref{mon} gives a normalized difference between $-o(1)$ and $b+o(1)$. The error in \eqref{box} divided by $L$ vanishes. Send $h\downarrow0$ then $\epsilon\downarrow0$. This proves \eqref{level} and \eqref{gap} in expectation.

Near zero, choose a compact set of mass $1-\epsilon$ or more on which the transformed derivatives of Lemma~\ref{minor} work, using a finite cover for all sufficiently small $|t|$. All boxes meeting the compact set then obey the shrinking-time calculation whenever $|t|\ge h^{a/(4N)}$. Bound the complementary mass by \eqref{cap} as before. This proves \eqref{early} in expectation along every allowed sequence.

\subsection{One deterministic choice for all the observations}
We include the argument because separate choices for each time would give weaker quantifiers. The independent variables are the $NM$ entire one-particle lists, each including permutation and phases. If $j$ lists change, orthogonality across boxes and telescoping the tensor product give input distance at most $2\sqrt{Nj/M}$. By unitarity and Lemma~\ref{control}, the normalized entropy at a fixed time changes by at most $C\sqrt{j/M}$.

For either of the two closed median events (value at most or at least a median), let $Y$ be Hamming distance to that event. Changing one list changes $Y$ by at most one. Therefore
\[
 \Prb(\pm(Y-\E Y)\ge u)\le \exp(-2u^2/(NM)).
\]
Indeed the successive conditional expectations on revealing the lists have increments conditionally supported in intervals of length one. Their centered exponential moments are bounded by $\exp(\lambda^2/8)$, since the second derivative of log moment generating function is a tilted variance at most $1/4$. Multiply the bounds and optimize. As $Y=0$ with probability at least $1/2$, $\E Y=O(\sqrt M)$. Outside a set of probability $2\exp(-c M^{1/2})$, distances to both events are at most $M^{3/4}$. Thus normalized entropy is within $C M^{-1/8}$ of the median, and also within $O(M^{-1/8})$ of the mean by boundedness.

There are $O((1+L)^N)$ distinct profiles of list lengths. A time net of cardinality polynomial in $1/h$ is also affordable, since $M^{1/2}\ge L^d$ with $d\ge2$. To verify this, applying $h\nabla$ termwise to $e_z=\sum_w (G^{-1/2})_{w,z}g_w^h$ and using the row-sum ($\ell^1$) Gram bound $\|G^{-1/2}-I\|_{1\to 1}=O(h^m)$ from Section~\ref{grid} together with $\|h\nabla g_{x,p}^h\|_2=(|p|^2+\tfrac{d}{2}h)^{1/2}\le C(1+\sqrt L)$ shows that for any sampled input each one-particle scaled gradient norm $\|h\nabla\phi_i\|_2$ is at most $C\sqrt{M R_h}\,(1+\sqrt L)$ by the triangle inequality. Since $\psi\in H^1=\mathcal Q(H_h)=\mathcal Q(|H_h|)$, $H_h\ge-Ch^{-2}$, and $V\le0$, spectral calculus yields $\langle |H_h|\rangle\le\tfrac12\|h\nabla\psi\|_2^2+2Ch^{-2}\le C M R_h(1+L)+2Ch^{-2}\le C h^{-d}$ (a fortiori $\le C h^{-d-2}$) for small $h$, in form sense. The spectral theorem gives
\[
 \|(U_h(t)-U_h(t'))\psi\|^2\le 2|t-t'|h^{-1}\langle |H_h|\rangle.
\]
Hence a mesh of step $h^{d+5}$ suffices by Lemma~\ref{control}, for the actual entropies and the means. The union bound over this net, profiles, and cuts tends to zero on every bounded interval. For each small $h$ choose a successful set of lists, enlarging the interval by a diagonal choice. Explicitly, for each integer $m\ge1$ choose decreasing thresholds $h_m\downarrow0$ below which the simultaneous deviation from the mean across all profiles, cuts, and $t\in[-m,m]$ is $<1/m$, and use this choice on $(h_{m+1},h_m]$ (extending by any normalized product state for $h\in(h_1,\ee^{-1})$, which does not affect the limit). This proves Theorem~\ref{sep}.

\subsection{Sharp order of the maximal gain}
At $t=1$, take the profile $\beta_i=d/2$ for every particle. Theorem~\ref{sep} gives entropy at least $(s(1)D-o(1))L$ on each cut. Dilation from Section~\ref{smooth} identifies this with a product input at Planck parameter one and time $T=h^{-3}$. Thus at large $T$ the maximal gain is at least $(s(1)D/3-o(1))\log T$. Dilation back, and complex conjugation for negative time, finish Theorem~\ref{capacity}.

\section{The exact range and a continuous counterexample}\label{range}
\noindent\textbf{Corollary~\ref{summary} with a simultaneous strengthening.}
For any fixed cut and any function $t_h$ with $h^{a/(4N)}\le |t_h|\to0$, the set of possible limits of $S_A(U_h(t_h)\psi_h)/L$ over pure product families with initial classical limit $\mu$ is exactly $[0,D]$. Here and below the products are normalized products of one-particle wave functions without ancillas.

Moreover there exists a \emph{single norm-continuous} family of pure product inputs with that Gaussian limit such that for every cut and every fixed $t\ne0$,
\begin{equation}\label{oscillation}
 \limsup_{h\downarrow0}\frac{S_A(U_h(t)\psi_h)}{L}
 -
 \liminf_{h\downarrow0}\frac{S_A(U_h(t)\psi_h)}{L}
 \ \ge\ D s(t)>0 .
\end{equation}
For this same family and $t_h=h^{1/(4N)}$, the set of subsequential limits is the whole interval $[0,D]$ on every cut.

\begin{proof}
\emph{A ceiling for every product preparation without ancillas at times tending to zero.}
The argument bounds the number of physical modes on the smaller side. It does not apply to products in which the particles carry local ancillas, and we claim no ceiling for them. First we prove $\limsup S_A/L\le D$ whenever $t_h\to0$, even without the lower constraint on $|t_h|$. The ordinary initial position and scaled momentum laws are tight, and the position law converges to the Gaussian marginal. Indeed integrating out one set of Husimi variables gives the other ordinary law convolved with a Gaussian of covariance $hI/2$, by Plancherel. Removing this vanishing noise preserves the weak limits, by testing bounded Lipschitz functions.

Fix $\epsilon>0$. Choose $0\le\chi\le1$ smooth, compactly supported away from the collision planes, with $\|(1-\chi)\psi_h\|_2\le\epsilon$ for small $h$. This is possible because the limiting position law gives the planes zero mass. Let $w_h$ be the projection of $\psi_h$ to a fixed large scaled momentum ball with $\|\psi_h-w_h\|_2\le\epsilon$. Evolve $w_h$ with a potential in $C_c^\infty(\R^{dN})$ agreeing with $V$ on a neighborhood of $\operatorname{supp}\chi$, obtaining $w_h(t)$. Conservation of this regularized energy gives $\|h\nabla w_h(t)\|_2\le C_\epsilon$. The residual for $\chi w_h(t)$ in the original equation is just the kinetic commutator, of norm at most $C_\epsilon h$ by the product rule. The input momentum cutoff puts $w_h$ in $H^2$, and the spatial cutoff avoids the singular domain. Duhamel yields
\[
 \|U_h(t_h)\psi_h-\chi w_h(t_h)\|_2
     \le 2\epsilon+C_\epsilon |t_h|.
\]
The smaller-side oscillator expectation on the second vector is at most $C_\epsilon$ by compact support and the gradient bound. Projecting to modes below $L$ thus costs another $o(1)$ in norm. This uses rank at most $C(1+L/h)^D$. Apply the upper estimate in \eqref{enttail} to the exact vector, then send $\epsilon\downarrow0$. This proves the ceiling. For each $\lambda\in[0,D]$ choose $\beta_i=\lambda/N$ in \eqref{early} to attain it.

\medskip\noindent\emph{Continuity without a common leading coefficient.}
Set $h_n=1/n$ and $h'_n=h_n(1-h_n^{d+6})$ for integers $n\ge2$, noting that $h_{n+1}<h'_n<h_n$ because $n^{d+6}>n+1$ for $d\ge2$. Fix $n_0$ large enough that the preparations of Theorem~\ref{sep} exist for $n\ge n_0$ and that, by the overlap estimate below, all adjacent one-particle endpoints have scalar products of modulus at most $1/2$. Extend constantly by $\psi_h=\psi_{h_{n_0}}$ for $h\ge h_{n_0}$. At $h_n$ take the preparation of Theorem~\ref{sep} with every $\beta_i=d/2$ (the dense choice). At $h'_n$ take the preparation with $\beta_i=0$ (the sparse choice) constructed at $h_n$, dilated in position by $\lambda_n=(h'_n/h_n)^2$. Specifically let $\mathcal D_\lambda f(x)=\lambda^{-dN/2}f(x/\lambda)$. Since
\[
 U_{h'}(t)\mathcal D_{(h'/h)^2}
   =\mathcal D_{(h'/h)^2} U_h\big(t(h/h')^3\big),
\]
this replaces $t$ by $t+O(|t|h_n^{d+6})$ at $h_n$. By the time estimate in Section~\ref{assembly} and Lemma~\ref{control}, the change in normalized entropy is $o(1)$ on bounded time intervals, including the change of logarithmic denominator. The same estimate applies when comparing $(h'_n)^{1/(4N)}$ with $h_n^{1/(4N)}$ after the time rescaling. Thus the paired endpoint gap has lower limit at least $Ds(t)$ for every fixed nonzero time, by \eqref{gap}. At $t_h=h^{1/(4N)}$ the two endpoint sequences tend to $D$ and zero by \eqref{early}.

Join consecutive endpoints ($h_n,h'_n,h_{n+1},\ldots$) by taking the normalized linear interpolation of each one-particle factor. Note that both types of connecting intervals---$[h'_n,h_n]$ (both endpoints constructed at $h_0=h_n$, with $\lambda=1$ at $h_n$ and $\lambda=\lambda_n$ at $h'_n$) and $[h_{n+1},h'_n]$ (sparse endpoint at $h_0=h_n,\lambda=\lambda_n$ and dense endpoint at $h_0=h_{n+1},\lambda=1$)---join one sparse and one dense endpoint with $h_0/h=1+O(1/n)$ and $\lambda=1+O(n^{-(d+6)})$. We check that the normalization is legitimate and preserves the limit. In the following estimates $h$ is anywhere in either type of connecting interval. The endpoint parameters divided by $h$ tend uniformly to one. Each uncorrected endpoint packet is, up to a scalar phase, a Gaussian of squared width parameter $h_0\lambda^2$ centered at position $\lambda x$ and scaled momentum $hp/(h_0\lambda)$, where $h_0$ is its construction parameter and $\lambda$ the position dilation, either one or $\lambda_n$. The width parameter divided by $h$ tends to one. The absolute Husimi amplitude at $z$ is bounded by $C\exp(-c|z-z_0|^2/h)$ about this transformed center $z_0$, by completing the square. Thus the cross integral in absolute value for any two packets is bounded by $C\exp(-c'|z_0-z'_0|^2/h)$. The Gram corrections have negligible norm uniformly, by unitarity of dilation and the Husimi isometry.

Within either endpoint the transformed centers retain separation at least $c\sqrt h L^2$. Consequently each endpoint still has the same weak limit at every intermediate parameter, by the diagonal argument of Section~\ref{grid}, since the center transformations tend to the identity on compact sets. Between the two endpoints every sparse center has sum of absolute cross integrals over all dense centers at most $C$, by packing disjoint balls and summing Gaussian tails. If $n_s,n_d$ are the two one-particle packet counts, the integral of the absolute cross term of the normalized sums is at most $C\sqrt{n_s/n_d}+o(1)=o(1)$, since $n_s=\exp(o(L))$ and $n_d=\exp(dL/2+o(L))$. In particular the scalar product tends to zero. For interpolation weights $1-\theta,\theta\in[0,1]$, the squared norm is $(1-\theta)^2+\theta^2+o(1)$, and it is at least $1/4$ by the choice of $n_0$. A different way to join two preparations without changing the classical limit, through a third vector, is in Section~3.1 of the three-way note in \cite{RT27}. Hence the Husimi density of $\big((1-\theta)\phi_s+\theta\phi_d\big)/\big\|(1-\theta)\phi_s+\theta\phi_d\big\|_2$ differs in $L^1(\R^{2d})$ by $o(1)$ uniformly in $\theta$ from the convex combination $\frac{(1-\theta)^2}{(1-\theta)^2+\theta^2}\rho_s^{(h)}+\frac{\theta^2}{(1-\theta)^2+\theta^2}\rho_d^{(h)}$ of the two endpoint Husimi densities, both of which converge weakly to the one-particle Gaussian law. The normalized interpolant therefore has the same weak limit, uniformly in $\theta$. Taking products proves the claim for the family.

The endpoint gaps alone imply \eqref{oscillation}. For a continuous time function $t=t(h)$ the normalized entropy is continuous at each small $h_0>0$. Indeed, since the product dilation $\mathcal D_{(h_0/h)^2}$ is a product unitary across every cut, the intertwining identity yields
\[
 S_A\big(U_h(t(h))\psi_h\big)
 =S_A\big(\mathcal D_{(h_0/h)^2}U_h(t(h))\psi_h\big)
 =S_A\!\Big(U_{h_0}\big(t(h)(h_0/h)^3\big)\,\mathcal D_{(h_0/h)^2}\psi_h\Big).
\]
As $h\to h_0$, strong continuity of $\lambda\mapsto\mathcal D_\lambda$ and $s\mapsto U_{h_0}(s)$ together with norm continuity of $h\mapsto\psi_h$ show that $U_{h_0}(t(h)(h_0/h)^3)\mathcal D_{(h_0/h)^2}\psi_h$ converges in $L^2$ to $U_{h_0}(t(h_0))\psi_{h_0}$, both at the fixed parameter $h_0$ and within a bounded time interval. Applying Lemma~\ref{control} at the fixed parameter $h_0$ therefore gives continuity of $h\mapsto S_A(U_h(t(h))\psi_h)/L$ at $h_0$. Apply the intermediate value theorem between endpoints at $t_h=h^{1/(4N)}$ and use the ceiling. This proves the last assertion.
\end{proof}

\clearpage
\section{What is determined, and what remains open}
A weak classical limit says how much probability is in a fixed phase-space box. It does not record the number of distinguishable quantum packets packed into that box. On regular boxes, and for the full state with equal exponents in the time regime of \eqref{early}, the packet count contributes $\sum_i\beta_i$ units of normalized entropy until the smaller subsystem runs out of modes at $D$. At a fixed time the classically singular part may add an unknown contribution of order $L$. The tidal derivatives in Lemma~\ref{minor} are what make the packet labels distinguishable after a short time. The phase inequality in Lemma~\ref{mix} prevents a gain on regular boxes from being canceled in the mean by an uncontrolled loss elsewhere.

The gap \eqref{gap} excludes a universal leading coefficient, even for a common Gaussian weak limit, fixed masses, fixed nonzero time, and fixed cut, with no moment hypothesis on the inputs and no regularity hypothesis on the classical flow (compare \cite{RT27}). The proof does not determine the universal worst-case lower growth rate for \cite[Theorem~12.3]{paper} at a fixed nonzero time, the optimal constant in \eqref{cap}, or the behavior on the classically singular fraction. In particular a zero coefficient in \eqref{early} asserts only sublogarithmic growth along those times.

\paragraph{The finite core checked in Lean.}
The following polynomial identity is the algebraic step behind Lemma~\ref{mix} and the particlewise matching in \eqref{purity}. For independent phases on the circle it is contained in \cite{HM07,NTM12}. For arbitrary finite complex matrices $B_1,\ldots,B_n$ of common rectangular shape, independently average each $\zeta_i$ over the three cube roots of unity and put $Y=\sum_i\zeta_i B_i$. Then
\[
 \boxed{\displaystyle
 \E\Tr\big[(Y^*Y)^2\big]=
 \Tr\Big[\Big(\sum_i B_i^*B_i\Big)^2\Big]+
 \Tr\Big[\Big(\sum_i B_i B_i^*\Big)^2\Big]-
 \sum_i\Tr\big[(B_i^*B_i)^2\big] .}
\]
Expand the trace. The only surviving index quadruples have equal multisets in the conjugated and unconjugated positions. Their two matchings intersect exactly on the all-equal quadruples.

The accompanying package \texttt{NewtonianEntanglementCore}, for Lean~4.36.0 with Mathlib, contains machine-checked proofs of this identity and of the following finite statements:
\begin{itemize}\setlength{\itemsep}{1pt}
\item the factor-two fourth-moment bound used in the proof of Lemma~\ref{mix}, for finite matrices and finitely many summands, and its failure for $\pm1$ phases, with ratio exactly $5/2$, on one orthonormal family of four $4\times4$ matrices;
\item the combinatorial inequality \eqref{count} for every $N\ge2$;
\item $\det(I_d-3ee^{\mathsf T})=-2$ for every real unit vector $e$ and every $d\ge2$;
\item a finite-dimensional R\'enyi-2 analogue of Lemma~\ref{mix}: if $X_1,\dots,X_n$ are Hilbert--Schmidt orthonormal complex matrices of a common shape, $w_j\ge0$, $\sum_jw_j=1$, the $\zeta_j$ are independent uniform cube roots of unity, $P(X)=\Tr[(X^*X)^2]$, and $Y=\sum_j\sqrt{w_j}\zeta_jX_j$, then
\[
 \E[-\log P(Y)]\ \ge\ -\log\Big(\sum_jw_jP(X_j)\Big)-\log2 .
\]
\end{itemize}
The last statement does not imply Lemma~\ref{mix}. It concerns R\'enyi-2 entropy in finite dimension, and its right side contains the logarithm of the mean purity rather than the mean of the entropies. The von Neumann bound, the interpolation that gives it, and its extension to infinite Schmidt rank are proved only in Section~\ref{phase}.

\paragraph{Disclosure and verification note.}
This work was developed with AI assistance in mathematical exploration, proof drafting, and verification; the author takes full responsibility for all mathematical statements and proofs. The analytic proofs of Theorems~\ref{capacity} and~\ref{sep}, Corollary~\ref{summary}, and Lemmas~\ref{cut}--\ref{minor} are presented self-containedly modulo standard cited foundations. None of these statements is formalized in Lean~4; they remain pending independent human peer review. The Lean package proves the finite statements listed above and related algebraic consequences. It does not prove the von Neumann inequality of Lemma~\ref{mix}, even in finite dimension. A companion standalone zero-floating-point Python script (\texttt{verify\_ne\_discrete.py}) tests finite instances: the cube-root fourth-moment identity on two sample matrix families in exact Eisenstein arithmetic, its failure for Rademacher $\pm1$ phases, the shrinking-time inequality of Section~\ref{regular} for $N\le12$, and the integer tidal determinant at one exact sample vector in each dimension $d\in\{2,3\}$. Neither the package nor the script is a machine-checked proof of the continuum Schr\"odinger theorems.

\end{document}